\documentclass[11pt]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\input{glyphtounicode}
\usepackage[utf8]{inputenc}
\usepackage{amssymb}
\usepackage[margin=1.1in]{geometry}
\usepackage[hidelinks]{hyperref}

\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{remark}

\newcommand{\Z}{\mathbb Z}
\newcommand{\eps}{\varepsilon}

\newcommand{\spn}[1]{\langle #1\rangle}

\title[Counting groups by presentation length]{Counting groups by presentation length}
\author{Chris Ozols}
\date{December 24, 2026}

\begin{document}

\begin{abstract}
Problem 12.56 of the Kourovka Notebook, posed by A.~Mann, asks about the number $F(n)$ of isomorphism types of groups with a presentation of length at most $n$. We prove that $F(n)^{1/n}\sim n/(e\log n)$. More precisely, $\log F(n)=n(W+1/W-3/2)+O(n^{79/80})$, where $We^W=n\sqrt e$. We also note that $F$ is upper semicomputable and has the Turing degree of the halting problem, which follows from known theorems. The proof comes from a run by Bruce Allen. These growth and computability results have been checked in Lean~4. The proofs were found by AI systems, as described in Section~\ref{sec:provenance}.
\end{abstract}

\maketitle

\section{Introduction}

A.~Mann posed Problem 12.56 of the Kourovka Notebook~\cite{Kou}.
\begin{quote}
Let $\left< X\mid R\right>$ be a finite
presentation (the words in $R$ are assumed cyclically reduced).
Define the {\it length\/} of the presentation to be the sum of the
number of generators and the lengths of the relators. Let $F(n)$
be the number of (isomorphism types of) groups that have a
presentation of length at most~$n$. What can one say about the
function $F(n)$? It can be shown that $F(n)$ is not recursive
(D.\,Segal) and it is at least exponential (L.\,Pyber).
\end{quote}
We count all groups, finite or infinite, and charge one for every generator, even if it occurs in no relator. We allow the empty presentation. Deleting empty and repeated relators preserves the group and does not increase the length, so we can use sets or lists of relators. The function $F$ is nondecreasing. We take $n$ to be a nonnegative integer and use natural logarithms.

\begin{theorem}\label{thm:growth}
We have $0<F(n)<\infty$. Put $\lambda=\log n$, $A=n(\lambda-\log\lambda)$ and $B=n\log\lambda/\lambda$ for $n\ge2$. Then
\begin{align*}
 \log F(n)&\le A+2n &&(n\ge3),\\
 \log F(n)&\ge A-6n &&(n\ge e^{10}),\\
 A-n+\tfrac12 B&\le\log F(n)\le A-n+2B &&(n\ge e^{201}).
\end{align*}
In particular $\log F(n)=A-n+O(B)$ and $F(n)^{1/n}\sim n/(e\log n)$.
\end{theorem}

\begin{theorem}\label{thm:power}
For $n\ge2$ let $W>1$ be the unique solution of $W+\log W=\lambda+1/2$, equivalently $We^W=n\sqrt e$. Put
\[
 H=n(W+1/W-3/2),\qquad
 M=\max_{1\le r\le n}\Phi(r),\qquad
 \Phi(r)=\log\frac{(2r)^{n-r}}{2^r r!}
\]
where $r$ is an integer. For $n\ge e^{2000}$ we have
\[
 H-n^{79/80}\le\log F(n)\le H+4\sqrt n,\qquad
 |\log F(n)-M|\le n^{79/80}.
\]
\end{theorem}

\begin{theorem}\label{thm:degree}
The function $F$ is not recursive. There is a computable function $a(t,n)$ of two nonnegative integers such that for each $n$ the sequence $a(t,n)$ is nonincreasing in $t$ and eventually equals $F(n)$. The function $F$ and the halting problem are Turing reducible to each other.
\end{theorem}

\subsection*{Earlier bounds and method}
Mann credits D.~Segal with nonrecursiveness and L.~Pyber with an exponential lower bound. For fixed $r\ge2$ the number of types given by one cyclically reduced relator of length $\ell$ on $r$ generators lies between positive multiples of $(2r-1)^\ell/\ell$ by Kapovich, Schupp and Shpilrain~\cite[Corollary~3.3]{KSS}. Kapovich and Schupp~\cite[Theorem~B]{KS} proved that it is asymptotic to $(2r-1)^\ell/(2\ell\,2^r r!)$. Taking $\ell=n-r$ gives $\liminf F(n)^{1/n}\ge 2r-1$ for each fixed $r$, so $F(n)^{1/n}\to\infty$. For $q\ge1$ such relators Kapovich~\cite[Theorem~D]{K} obtains $(2r-1)^{q\ell}/(2^{r+q}r!\,q!\,\ell^q)$ up to a factor tending to one for fixed $r,q$.

The estimate $\log F(n)=\Theta(n\log n)$ can also be obtained from known results. By a theorem of Droms~\cite{Dr} the right-angled Artin groups of nonisomorphic finite graphs are not isomorphic. A graph with $v$ vertices and $m$ edges gives a presentation of length $v+4m$. Counting the graphs with $v=\lfloor n/\log n\rfloor$ and $m=\lfloor(n-v)/4\rfloor$ gives
\[
 \log F(n)\ge\tfrac14 n\log n-\tfrac12 n\log\log n-O(n).
\]
An upper bound of order $n\log n$ follows by counting presentations. Babai, Goodman, Kantor, Luks and P\'alfy~\cite[proof of Proposition~8.6]{BGKLP} use the bound $k^k$ for the number of finite groups with a presentation of length $k$, in a slightly different convention. To our knowledge, the leading coefficient and the finer terms in Theorems~\ref{thm:growth} and~\ref{thm:power} are new.

Theorem~\ref{thm:degree} is a short consequence of work of C.~F.~Miller~III, by which isomorphism of finite presentations is a universal computably enumerable equivalence relation~\cite[Corollary~2.6]{NS}. We include a proof.

The number of generators that maximizes $\Phi$ is asymptotic to $n/(2\log n)$. The denominator $2^r r!$ counts signed permutations of the generators. For the upper bound we can divide by this number after removing unused generators. For the lower bound we adjoin an involution commuting with a word $w$ in a free group. By Bass--Serre theory the resulting group determines $\spn w$ up to automorphism of the free group. We use Whitehead's theorem and the strictly minimal words of Kapovich, Schupp and Shpilrain to bound the number of choices for $w$ in one orbit. We count such words when the rank grows and each generator occurs about $2\log n$ times. For the bound starting at $e^{10}$ we use three primes and an argument in the Cayley tree. The computability proof uses the Adian--Rabin construction and a theorem of Fridman, Clapham and Boone.

\section{Upper bounds}\label{sec:upper}

We will use
\begin{equation}\label{eq:fact}
 0\le \log j!-j\log j+j\le 1+\tfrac12\log j\qquad(j\ge1).
\end{equation}
Indeed $\int_1^j\log t\,dt$ lies between the trapezoidal sum $\log j!-\frac12\log j$ and the right endpoint sum $\log j!$, by concavity and monotonicity. In particular $\binom mj\le(em/j)^j$ for $1\le j\le m$.

\begin{lemma}\label{lem:upper}
For $n\ge1$, with $p(n)$ the number of partitions of $n$, we have
\[
 F(n)\le 1+\sum_{r=1}^n(4r)^{n-r},\qquad
 F(n)\le(n+1)^3 p(n)\max\{1,e^M\},
\]
where for $n=1$ we use the same definition of $M$.
\end{lemma}
\begin{proof}
The empty presentation gives the trivial group, the only type for rank zero. With $r\ge1$ generators, a list of nonempty relators of total length $\ell>0$ is given by $\ell$ letters and a subset of the $\ell-1$ spaces between them. Including the empty list gives at most $1+\frac12\sum_{\ell=1}^{n-r}(4r)^\ell\le(4r)^{n-r}$ choices, by the geometric sum formula since $4r\ge4$.

For the second bound let $k$ generators be unused and $r$ used. The group is the free product of a free group of rank $k$ and the group on the used generators with the given relators, by the presentation. Delete empty relators. For $r>0$ list the remaining ones by nonincreasing length. For a fixed partition of $\ell$ there are at most $(2r)^\ell$ lists. Signed permutations act on the lists using all $r$ generators. Fixing a list fixes every letter occurring and its inverse, so the action is free. Each orbit gives just one type since these substitutions induce isomorphisms. Thus for fixed $k,r,\ell$ with $k+r+\ell\le n$ we get at most $p(\ell)(2r)^\ell/(2^r r!)\le p(n)e^M$ types, since we can append ones to partitions. For $r=0$ there is at most one type per triple. There are at most $(n+1)^3$ triples.
\end{proof}

Thus $F$ is finite and positive, also at $0$. For $n\ge3$ put $L=\log(4n/\lambda)$. If $r\le n/\lambda$ then $(n-r)\log(4r)\le nL$ for $1\le r$. Otherwise write $r=tn/\lambda$ with $1<t\le\lambda$. Since $\log u\le u/e$ for $u>0$ by maximization, $L\ge\lambda-\lambda/e>\lambda/e$ and $(\lambda-t)\log t\le\lambda t/e<tL$. Thus again $(n-r)\log(4r)\le nL$. The first bound gives $\log F(n)\le nL+\log(n+1)\le A+2n$, since $\log(n+1)/n$ decreases and $\log 4+(\log4)/3<2$.

For $v>0$ we have
\[
 p(n)e^{-nv}\le\prod_{i=1}^n(1-e^{-iv})^{-1},\qquad
 \log\prod_{i=1}^n(1-e^{-iv})^{-1}
 \le\sum_{j\ge1}\frac{1}{j(e^{jv}-1)}\le\frac2v.
\]
Expand the factors by multiplicity of each part, then expand the logarithms and sum first over $i$, using $e^{jv}-1\ge jv$ and $\sum j^{-2}\le1+\int_1^\infty t^{-2}dt$. Taking $v=\sqrt{2/n}$ gives $\log p(n)\le2\sqrt{2n}$. Since $\Phi(1)=(n-2)\log 2$ and $3(\lambda+1)\le\sqrt n$ for $\lambda\ge40$, we obtain
\begin{equation}\label{eq:upper}
 \log F(n)\le M+4\sqrt n\qquad(\lambda\ge40).
\end{equation}

\begin{lemma}\label{lem:max}
For $n\ge2$ put $h(s)=(n-s)\log s+s/2$ for $s>0$. Its maximum is $H$, attained at $s_*=n/W$, and $\Phi(r)\le h(2r)$ for $1\le r\le n$. For $\lambda\ge40$,
\[
 H-\lambda-1\le\Phi(\lfloor s_*/2\rfloor)\le M\le H.
\]
Every maximizer $r$ of $\Phi$ satisfies $|2r-s_*|\le s_*\sqrt{5(\lambda+1)/n}$ in this range.
\end{lemma}
\begin{proof}
The equation for $W$ has a unique solution greater than one since $t+\log t$ increases from $1$ to infinity on $[1,\infty)$ and $\lambda+1/2>1$. Exponentiating gives the other equation. With $P=\lambda+1/2$ we have
\begin{equation}\label{eq:W}
 P-\log P<W<P,\qquad \log s_*=W-1/2.
\end{equation}
Now $h'(s)=n/s-\log s-1/2$ vanishes at $s_*$ and $h''(s)=-1/s-n/s^2<0$. Substitution gives $h(s_*)=H$. By \eqref{eq:fact},
\[
 0\le h(2r)-\Phi(r)=\log r!-r\log r+r\le1+\tfrac12\log r.
\]
For $\lambda\ge40$ we have $n/P<s_*<n$. On $[s_*-2,s_*]$ we have $s\ge s_*/2>n/(2\lambda+1)$, so $|h''(s)|\le 2(2\lambda+1)^2/n<1/2$. Taylor's formula gives $h(2\lfloor s_*/2\rfloor)\ge H-1$, proving the bounds on $M$.

If $\eta=|s/s_*-1|\le1/2$, then $H-h(s)\ge2n\eta^2/9$ since $-h''\ge4n/(9s_*^2)$ between $s$ and $s_*$. For $\eta>1/2$ the loss is at least $n/18$ by monotonicity on each side. At $s=2r$ for a maximizer it is at most $\lambda+1<n/18$. This proves the assertion, and $r\sim n/(2\lambda)$ follows from \eqref{eq:W}.
\end{proof}

For $\lambda\ge40$ put $c=\lambda-1/2$, $u=(\log c)/c$ and $J=n(\lambda-1-\log c+u)$.

\begin{lemma}\label{lem:J}
If $\lambda\ge40$, then $\log F(n)\le H+4\sqrt n\le J+3nu^2\le A-n+2B$.
If also $c\le y\le c+1.02$, then $h(n/y)\ge J-2n(\log c)/c^2$.
\end{lemma}
\begin{proof}
The first inequality follows from \eqref{eq:upper} and Lemma~\ref{lem:max}. With $v=y/c$ we have
\[
 \frac{J-h(n/y)}n
 =\log v+1/v-1+u(1-1/v)-\frac{\log v}{cv}.
\]
The first three terms together are $\int_1^v(t-1)t^{-2}\,dt$. This is at least $(1-v)^2/2$ for $v\le1$ and at most $(v-1)^2/2$ for $v\ge1$, by comparison with $t-1$. At $y=W$ we have $1/2<v<1$ by \eqref{eq:W} and $c+\log c>c+1$. The right side is at least $(1-v)^2/2-2u(1-v)\ge-2u^2$. For $1\le v\le1+1.02/c$ it is at most $(v-1)^2/2+u(v-1)\le2(\log c)/c^2$.

Finally $4/\sqrt n\le1/\lambda^2\le u^2$, since $e^{\lambda/2}/\lambda^2$ increases for $\lambda\ge40$. We have $\log(\lambda/c)\le1/(2c)$, $\lambda/c\le1.02$ and $\log\lambda/\lambda\le0.1$. Hence
\[
 \frac{J+3nu^2-(A-n)}{B}
 \le\frac{0.51}{\log\lambda}+1.02+3(1.02)^2\frac{\log\lambda}{\lambda}<2.
 \qedhere
\]
\end{proof}

\section{Marking cyclic subgroups}\label{sec:marks}

Write $F_r$ for the free group with basis $x_1,\dots,x_r$, and $\Sigma$ for the set of $2r$ letters. We denote reduced and cyclically reduced length by $|w|$ and $\|w\|$. Recall that cyclically reduced conjugates differ by a cyclic permutation. Indeed in $g w g^{-1}$ with $w$ cyclically reduced, cancellation at either end of $w$ moves its end letter around the word and shortens $g$. If there is no such cancellation, cyclic reduction removes $g$ and $g^{-1}$. This also gives the minimum length in the conjugacy class. A nonempty cyclically reduced word has nonempty reduced positive powers, so $F_r$ is torsion-free.

Given nonempty reduced words $u_i\in F_r$ and primes $p_i$, $1\le i\le m$, mark each $u_i$ at $p_i$ by forming
\begin{equation}\label{eq:mark}
 G=\langle x_1,\ldots,x_r,z_1,t_1,\ldots,z_m,t_m
 \mid z_i^{-1}u_i,\ t_i^{p_i},\ z_i^{-1}t_i^{-1}z_it_i\ (1\le i\le m)\rangle .
\end{equation}
The new letters are distinct, so all relators are cyclically reduced, including $z_i^{-1}u_i$ since $u_i$ is reduced. The length is
\begin{equation}\label{eq:cost}
 r+\sum_i(2+1+|u_i|+p_i+4)=r+\sum_i(|u_i|+p_i+7).
\end{equation}

\begin{lemma}\label{lem:mark}
Let $\pi\colon G\to F_r$ fix the basis and send $z_i$ to $u_i$ and $t_i$ to $1$. Its kernel is the normal closure of the torsion elements. For each prime $p$,
\[
 \{\pi(C_G(g)):g\text{ has order }p\}
 =\{v\spn{u_i}v^{-1}:v\in F_r,\ p_i=p\}.
\]
An isomorphism between two groups of the form \eqref{eq:mark} induces an isomorphism of their free quotients carrying each of these families onto the corresponding family.
\end{lemma}
\begin{proof}
The presentation is the amalgam of a star of groups with center $F_r$ and leaves $K_i=\spn{z_i}\times\spn{t_i}\cong\Z\times C_{p_i}$. The $i$th infinite cyclic edge group maps to $\spn{u_i}$ and $\spn{z_i}$ by identifying the indicated generators. Both maps are injective. By Serre~\cite[Ch.~I, \S\S4.4--4.5, Theorem~9]{Se} the vertex groups embed and $G$ acts on a tree with this star as fundamental domain and these vertex and edge stabilizers. There are no inversions since the endpoints have different orbits.

An element of finite order fixes a vertex. Indeed the finite subtree spanned by a vertex orbit under that element is invariant. Removing leaves repeatedly leaves an invariant vertex or edge, and in the latter case both endpoints are fixed. Thus every nonidentity torsion element is conjugate to a nontrivial power of some $t_i$, of order $p_i$. Killing the $t_i$ leaves $z_i=u_i$ and no relations on the $x_j$, giving the assertion about the kernel.

A nontrivial power of $t_i$ fixes the vertex with stabilizer $K_i$ and no other vertex, since otherwise it would fix the path between them and edge stabilizers are torsion-free. Its centralizer preserves this vertex and equals $K_i$ since $K_i$ is abelian. As $\pi(K_i)=\spn{u_i}$ and $\pi$ is onto, conjugation gives the displayed equality. Isomorphisms preserve orders and centralizers in both directions, so they induce the asserted maps.
\end{proof}

In particular the induced map sends a marked word to a generator of a conjugate of a marked subgroup at the same prime. An infinite cyclic group has just two generators. Thus the image is conjugate to the corresponding word or its inverse, even for a proper power.

\subsection*{A lower bound using three primes}
Let $r\ge3$ and take the $2r-3$ pairs
\[
 E=\{\{1,2\}\}\cup\{\{j,i\}:1\le j\le2,\ 3\le i\le r\}.
\]
Mark $x_i$ at $2$ for every $i$ and $x_i x_j$ at $3$ for $\{i,j\}\in E$, $i<j$.

\begin{lemma}\label{lem:rigid}
Any automorphism of $F_r$ preserving the two families in Lemma~\ref{lem:mark} for these marks is a signed permutation followed by an inner automorphism.
\end{lemma}
\begin{proof}
Such an automorphism $\varphi$ sends $x_i$ to $g_i x_{s(i)}^{\eps_i}g_i^{-1}$ with $\eps_i=\pm1$. The map $s$ is a permutation since the images in the abelianization form a basis. Also $\|\varphi(x_i x_j)\|=2$ for $\{i,j\}\in E$.

Put $C_i=g_i\spn{x_{s(i)}}$. For $i\ne j$ write $x=x_{s(i)}$, $y=x_{s(j)}$ and take a shortest $u$ in $\spn x g_i^{-1}g_j\spn y$. Writing $g_i^{-1}g_j=x^a u y^b$ shows that $\varphi(x_i x_j)$ is conjugate to $x^{\eps_i}u y^{\eps_j}u^{-1}$. This is cyclically reduced since a nonempty $u$ neither starts with $x^{\pm1}$ nor ends with $y^{\pm1}$, and $x\ne y$. Its length is $2+2|u|$. This equals two exactly when $g_i^{-1}g_j\in\spn x\spn y$, that is, when $C_i$ meets $C_j$.

Thus $C_1,C_2$ meet in a single vertex $v$, since $\spn{x_{s(1)}}\cap\spn{x_{s(2)}}=1$. Each $C_i$ is a line in the Cayley tree of the basis. For $i\ge3$ choose vertices in $C_i\cap C_1$ and $C_i\cap C_2$. The path between them runs through $v$, since the paths to $v$ in the two lines have only $v$ in common. Hence $v\in C_i$ and $g_i$ can be replaced by $v$ for all $i$.
\end{proof}

Let $N$ be the number of classes under cyclic permutation of positive words of length $L\ge1$, using only $x_1,\ldots,x_r$ without inverses. Then $N\ge r^L/L$ since a class has at most $L$ words. Mark representatives of any $m$ of these classes at $5$, where $1\le m\le N$. By \eqref{eq:cost} the length is $r+10r+12(2r-3)+m(L+12)$. By the two lemmas a signed permutation must carry the chosen classes to those of any isomorphic example, allowing inversion. The image of each representative is cyclically reduced, and at most one of it and its inverse can be positive. Thus it determines at most one positive class. Since the target set has $m$ classes, it is determined by the signed permutation and the original set. Consequently
\begin{equation}\label{eq:three}
 F(35r-36+m(L+12))\ge\binom Nm/(2^r r!).
\end{equation}

For $\lambda\ge10$ take
\[
 L=\lceil\lambda^2\rceil,\qquad r=\left\lfloor\frac n{36\lambda}\right\rfloor,\qquad
 m=\left\lfloor\frac{n-35r+36}{L+12}\right\rfloor.
\]
Since $e^\lambda/\lambda^j$ increases for $\lambda>j$, comparison at $10$ gives $r\ge61$ and $n-35r\ge0.9n>\lambda^2+13\ge L+12$. Thus $1\le m\le n/L\le n/\lambda^2$. Also $N\ge n$ since $\log r>4$ and $4\lambda^2>\lambda+\log(\lambda^2+1)$. As $(N-i)/(m-i)\ge N/m$ for $0\le i<m$, we have $\binom Nm\ge(N/m)^m$. Using \eqref{eq:three} and \eqref{eq:fact} gives
\begin{align*}
 \log F(n)&\ge mL\log r-m\log(Lm)-r\log(2r)+r-\lambda\\
 &\ge(n-36r)\log r-(L+12m)\lambda-m\log(Lm)-\lambda.
\end{align*}
Here $m(L+12)>n-35r+36-(L+12)$ by rounding, and we dropped the positive term $r(1-\log2)$. From $\log(1-z)\ge-2z$ for $z=36\lambda/n\le1/2$ we get $\log r\ge\lambda-\log\lambda-\log36-72\lambda/n>0$.
Using $n-36r\ge n(1-1/\lambda)$ and $12m\lambda+m\log(Lm)\le13n/\lambda$ gives
\[
 \log F(n)\ge A-(1+\log36)n-13n/\lambda-\lambda^3-74\lambda .
\]
Now $1+\log36<4.584$ and $(\lambda^3+74\lambda)e^{-\lambda}$ decreases from less than $0.08$ at $10$ to less than $10^{-8}$ at $32$. This proves the bound $A-6n$, and even $A-5n$ for $\lambda\ge32$.

\section{One marked word}\label{sec:whitehead}

Let $r\ge2$. For a cyclically reduced word $w=y_1\cdots y_\ell$, $\ell\ge1$, form its Whitehead graph on $\Sigma$ with edges $\{y_j,y_{j+1}^{-1}\}$, taking indices modulo $\ell$. There are no loops. Counting with multiplicity, write $d(a)$ for the degree of $a$ and $\partial U$ for the number of edges with just one end in $U\subseteq\Sigma$. Each occurrence of $x_i^{\pm1}$ contributes one to each of $d(x_i)$ and $d(x_i^{-1})$.

\begin{lemma}\label{lem:orbit}
Let $\mathcal S$ be a family of cyclically reduced words of the same length $\ell\ge1$ in $F_r$. Suppose each word satisfies $\partial U>\max_{a\in\Sigma}d(a)$ whenever $2\le|U|\le2r-2$. Then $F(r+\ell+9)\ge|\mathcal S|/(2\ell\,2^r r!)$.
\end{lemma}
\begin{proof}
Fix $w\in\mathcal S$. We recall the argument of Kapovich, Schupp and Shpilrain \cite[Definitions~1.3 and~4.2, Proposition~4.3, Lemma~4.7]{KSS}. Whitehead automorphisms of the first kind are the signed permutations. Those of the second kind are given by a letter $a$ and a set $U$ with $a\in U$, $a^{-1}\notin U$. With $\alpha$ the indicator of $U$, the map $\tau$ fixes $a$ and sends
\[
 y\longmapsto a^{-\alpha(y^{-1})}y a^{\alpha(y)}\qquad(y\ne a^{\pm1}).
\]
These maps respect inverses and are inverted by reversing the signs of the added exponents. For $U=\{a\}$ or $\Sigma\setminus\{a^{-1}\}$ the map is the identity or conjugation by $a^{-1}$.

The length formula in our convention is
\[
 \|\tau(w)\|-\ell=\partial U-d(a).
\]
Indeed, replace each $y_j=a^{\pm1}$ by an empty word and insert at every junction $j$ a power of $a$ with exponent $\alpha(y_j)-\alpha(y_{j+1}^{-1})$. This gives the image cyclically, since for $y=a^{\pm1}$ we have $a^{-\alpha(y^{-1})}a^{\alpha(y)}=y$. For a power of $a$ we have $\partial U=d(a)=\ell$ and $\tau(w)=w$. Otherwise between consecutive surviving letters $y,y'$ separated originally by $a^m$ the exponents sum to $m+\alpha(y)-\alpha((y')^{-1})$. For $m>0$ the first and last exponents are $\alpha(y)$ and $1-\alpha((y')^{-1})$, with all intervening exponents $1$. For $m<0$ they are $\alpha(y)-1$ and $-\alpha((y')^{-1})$, with intervening exponents $-1$. For $m=0$ there is just one exponent. Thus no inserted powers cancel. If $y'=y^{-1}$ their sum is $m\ne0$ by reducedness, so no surviving letters cancel either. There are $\ell-d(a)$ surviving letters and $\partial U$ nonzero exponents.

The two exceptional sets above give inner automorphisms. For every other $U$ the cut hypothesis gives $\partial U>d(a)$. Thus every noninner Whitehead automorphism of the second kind increases cyclic length, so $w$ is strictly minimal. By Whitehead's theorem \cite[Proposition~1.2]{KSS}, a cyclically reduced word of nonminimal length in its automorphic orbit can be shortened in cyclic length by a Whitehead automorphism. Thus $w$ is minimal. The same theorem joins any two minimal words in its orbit by Whitehead automorphisms preserving cyclic length at each step. At each step the current word is conjugate to $\rho(w)$ for a signed permutation $\rho$. Indeed this holds initially and persists under signed permutations. For a step $\tau$ of the second kind, $\rho^{-1}\tau\rho$ is of the second kind with multiplier $\rho^{-1}(a)$ and set $\rho^{-1}(U)$ and preserves the cyclic length of $w$. Thus it is inner, so $\tau$ is inner too. This proves the assertion by induction.

Mark only $w$ at $2$, at total length $r+\ell+9$. By Lemma~\ref{lem:mark}, an isomorphic example from $w'$ requires $w'$ or its inverse to be in the automorphic orbit of $w$. It is minimal by equality of lengths, so is a cyclic permutation of some $\rho(w)$. This leaves at most $2\ell\,2^r r!$ choices of $w'$.
\end{proof}

\section{Counting strictly minimal words}\label{sec:count}

\begin{lemma}\label{lem:runs}
Choose an $m$-subset $S$ of $\Z/\ell\Z$ uniformly, $0<m<\ell$. For $1\le j<m$,
\[
 \Pr\bigl(\#\{i:i,i+1\in S\}\ge j\bigr)
 \le\frac{\ell}{\ell-m}\binom mj(m/\ell)^j.
\]
\end{lemma}
\begin{proof}
If $S$ has $b$ maximal runs of consecutive elements then it has $m-b$ such adjacencies. Marking the start of a run and composing $m$ and $\ell-m$ into $b$ positive run and gap lengths gives
\[
 \frac{\ell}{b}\binom{m-1}{b-1}\binom{\ell-m-1}{b-1}
 =\frac{\ell b}{m(\ell-m)}\binom m{m-b}\binom{\ell-m}b
\]
sets, since each has $b$ possible marks. The last binomial product counts $m$-sets meeting a fixed $m$-set in $m-b$ elements. Summed over $b\le m-j$ it is at most $\binom mj\binom{\ell-j}{m-j}$ by choosing $j$ common elements. Use $b\le m$ and divide by $\binom\ell m$, observing that $(m-i)/(\ell-i)\le m/\ell$ for $0\le i<j$.
\end{proof}

For positive integers $r,\ell$ put $d=\ell/r$, possibly nonintegral. For a nonempty family $\mathcal D$ of vectors of nonnegative integers $(d_1,\ldots,d_r)$ of sum $\ell$, put
\[
 T=T(\mathcal D)=\sum_{\mathbf d\in\mathcal D}\frac{\ell!}{\prod_i d_i!}.
\]
This counts the arrangements $g\colon\Z/\ell\Z\to\{1,\ldots,r\}$ with multiplicities in $\mathcal D$, before signs are assigned.

\begin{proposition}\label{prop:count}
Let $r\ge d^2$, $d\ge400$, and let $D$ be an integer. Suppose either
\begin{enumerate}
\item[(i)] $d_i=D=d$ for every $i$, or
\item[(ii)] $r\ge2^{33}$, $7d/8\le d_i\le D\le9d/8$ for every $i$, and $\log(r^\ell/T)\le r(d/1024-1.6)$.
\end{enumerate}
At least $2^{\ell-D-1}T$ cyclically reduced words with these multiplicities have $\partial U>D$ for all $2\le|U|\le2r-2$. Hence
\begin{equation}\label{eq:many}
 F(r+\ell+9)\ge\frac{2^{\ell-D-1}T}{2\ell\,2^r r!}.
\end{equation}
\end{proposition}
\begin{proof}
Fix a multiplicity vector and take $g$ uniformly among its arrangements. The word with letters $x_{g(j)}^{\eps_j}$ is cyclically reduced exactly when $\eps_j=\eps_{j+1}$ whenever $g(j)=g(j+1)$. If there are $\sigma$ such positions, at least $2^{\ell-\sigma}$ sign choices work, since each equality merges at most two classes of positions. Sampling two distinct positions gives
\[
 \mathbb E\sigma=\frac{\sum_i d_i(d_i-1)}{\ell-1}
 \le \frac{\ell(D-1)}{\ell-1}\le D.
\]
By convexity, $\mathbb E 2^{-\sigma}\ge2^{-\mathbb E\sigma}\ge2^{-D}$. Summing over all vectors gives at least $2^{\ell-D}T$ cyclically reduced words.

Suppose $\partial U\le D$, taking complements so that $2\le k=|U|\le r$. Let $S$ be the set of $s$ indices represented in $U$. Write
\[
 (q,a,\gamma)=(32,1,1/4)\ \text{in (i)},\qquad
 (q,a,\gamma)=(512,9/8,5/32)\ \text{in (ii)}.
\]
We bound the losses for $s\le r/q$ and $s>r/q$ separately.

\smallskip
\noindent\emph{Small sets.}
The number of internal edges of $U$ is $(\sum_{y\in U}d(y)-\partial U)/2$. In (i) this is at least $(k-1)d/2$. In (ii) it is at least $(7k-9)d/16\ge5(k-1)d/16$. Since $k-1\ge k/2\ge s/2$, either way $g^{-1}(S)$ has at least $j=\lceil\gamma ds\rceil$ adjacencies, one for each internal edge.

For fixed $S$ and fixed multiplicities, $g^{-1}(S)$ is uniform of size $m=\sum_{i\in S}d_i$ by permutation of positions. We have $7ds/8\le m\le ads$, $1\le j<m$ and $m/\ell\le as/r<1/2$. By Lemma~\ref{lem:runs} and $\binom mj\le2^m$, the probability that some $S$ of size $s\le r/q$ gives at least $j$ adjacencies is at most
\[
 2\binom rs 2^{ads}(as/r)^{\gamma ds}
 \le 2\left[e C(Cs/r)^{\gamma d-1}\right]^s,\qquad C=a2^{a/\gamma}.
\]
Here $C=16$ in (i) and $C<170$ in (ii), so $eC<2^9$ and $C/q\le1/2$. For $s\le15$, $Cs/r\le2^{-9}$, using $r\ge400^2$ in (i) and $r\ge2^{33}$ in (ii). The bracket is then at most $2^{18-45d/32}\le2^{-4d/3}$. For $s\ge16$ it is at most $2^{10-5d/32}\le2^{-d/8}$. Summing the two geometric series gives a probability at most $4(2^{-4d/3}+2^{-2d})\le2^{-D-2}$.
Even allowing all signs, we lose at most $2^{\ell-D-2}T$ words.

\smallskip
\noindent\emph{Large sets.}
Now $r/q<k\le r$. Choose $D$ of the $\ell$ junctions to include all crossings. In writing the word from left to right the first letter and those following chosen junctions have at most $2r$ choices each. At any other junction the inverse of the next letter must be on the same side as the present letter, leaving at most $2r-k$ choices. Ignoring the last junction and allowing all multiplicities, we lose at most
\[
 4^r\binom{\ell}{D}(2r)^\ell(1-1/(2q))^{\ell-D-1}
\]
words, since there are at most $4^r$ choices of $U$.

In both cases $\log(r^\ell/T)\le r(d/(2q)-1.6)$. Indeed in (i), \eqref{eq:fact} gives the upper bound $r(1+\frac12\log d)$, and $d/64-2.6-\frac12\log d$ is positive at $400$ and increasing thereafter. As $D\ge d$, we have $\binom\ell D\le(er)^D$. The logarithm of the ratio of our last count to $2^{\ell-D-2}T$ is therefore at most
\[
 r(\log4-1.6)+\log4+D(1+\log2+\log r)+(D+1)/(2q).
\]
The terms after the first have sum at most $2d(1+\log r)$ since $D\le9d/8$. Dividing this by $r$ gives at most $2(1+2\log d)/d<0.07$ by monotonicity and $r\ge d^2$. Thus the ratio is less than one. Subtracting both losses proves the count, and Lemma~\ref{lem:orbit} gives \eqref{eq:many}.
\end{proof}

\section{Lower bounds from the count}\label{sec:lower}

Put $E=\log(r^\ell/T)$. If $r+\ell+9\le n$ and the hypotheses of Proposition~\ref{prop:count} hold, \eqref{eq:many} gives
\begin{equation}\label{eq:loss}
 \log F(n)\ge\Phi(r)-(n-r-\ell)\log(2r)-E-(D+2)\log2-\log\ell .
\end{equation}
Equal multiplicities restrict the choice of $r$. Allowing them to vary will also reduce $E$.

\subsection*{Equal multiplicities}
For integers $d\ge400$ and $r\ge d^2$, case (i) gives
\[
 F(r(d+1)+9)\ge\frac{2^{rd-d-1}(rd)!}{(d!)^r\,2rd\,2^r r!},\qquad
 E\le r(1+\tfrac12\log d).
\] For $\lambda\ge201$ put
\[
 d=\lceil2\lambda\rceil-1,\qquad
 r=b\left\lfloor\frac{n-9}{b(d+1)}\right\rfloor,\qquad
 \ell=rd,\qquad b=1\ \text{or}\ d .
\]
Writing $R=9+b(d+1)$, we have $n-R<r(d+1)\le n-9$. Thus
\begin{equation}\label{eq:round}
 r\ge d^2,\qquad
 \lambda\le y=\frac n{2r}\le\frac{\lambda+1/2}{1-R/n}\le\lambda+0.51.
\end{equation}
Indeed $R\le 5\lambda^2$, $d+1\le 2\lambda+1$ and $n\ge1000\lambda^3$, the last by monotonicity of $e^\lambda/\lambda^3$. Using Lemma~\ref{lem:max} and $D\le9d/8$ in \eqref{eq:loss} gives
\begin{equation}\label{eq:roundloss}
 \log F(n)\ge h(n/y)-E-R\lambda-5\lambda,
\end{equation}
since $h(2r)-\Phi(r)\le\lambda$, $(D+2)\log2\le 3\lambda$ and $\ell\le n$.

\begin{proof}[Completion of the proof of Theorem~\ref{thm:growth}]
Take $b=1$ and $D=d\ge401$. From \eqref{eq:round},
\[
 \frac{h(n/y)}n=\lambda-\log y-\frac{\lambda-1/2-\log y}{y}
 \ge\lambda-\log\lambda-1+\frac{\log\lambda-0.01}{\lambda},
\]
since $\log y\le\log\lambda+0.51/\lambda$ and the fraction subtracted is at most $(\lambda-1/2-\log\lambda)/\lambda$. We have $E\le n(1+\frac12\log(2\lambda))/(2\lambda)$, and $R\lambda+5\lambda\le3\lambda^2$. Thus
\[
 \log F(n)\ge A-n+\frac n\lambda\left(\tfrac34\log\lambda-0.69\right)-3\lambda^2
 \ge A-n+\tfrac12 B
\]
because $\frac14\log\lambda>1$ and $3\lambda^3/n\le0.003$. Together with Sections~\ref{sec:upper} and~\ref{sec:marks} this proves all the inequalities. The two bounds give $\log F(n)=A-n+O(B)$. Dividing by $n$ and exponentiating gives $F(n)^{1/n}\sim n/(e\lambda)$ since $B/n\to0$.
\end{proof}

\subsection*{Allowing unequal multiplicities}
We use blocks of generators to keep the loss $E$ small. For a binomial variable $Y$ of mean $\mu>0$ we will use the Chernoff bound
\begin{equation}\label{eq:tail}
 \Pr(|Y-\mu|\ge t)\le2\exp\left(-\frac{t^2}{2(\mu+t/3)}\right)\qquad(t>0).
\end{equation}
Indeed, independence and $1+x\le e^x$ give $\mathbb E e^{z(Y-\mu)}\le\exp(\mu(e^z-1-z))$. For $|z|<3$ the series from degree two is bounded by $z^2/(2(1-|z|/3))$, since $j!\ge2\cdot3^{j-2}$ for $j\ge2$. On either tail the exponential with the corresponding sign of $z$ is at least $e^{|z|t}$. Taking $|z|=t/(\mu+t/3)$ proves \eqref{eq:tail}.

\begin{lemma}\label{lem:blocks}
Let $d=\ell/r$ for positive integers $\ell,r$, and split the $r$ indices into blocks of sizes $b_1,\ldots,b_K$. Put $s_k=\sum_{j\le k}b_j$, $s_0=0$ and $m_k=\lfloor d s_k\rfloor-\lfloor d s_{k-1}\rfloor$, and suppose $m_k>0$ for all $k$. Take all multiplicity vectors with block sums $m_k$ and $|d_i-d|\le\Delta$, where $\Delta>0$. If $Y_k$ is binomial with parameters $m_k,1/b_k$ and $b_k\Pr(|Y_k-d|>\Delta)\le1/2$ for each $k$, then
\[
 T\ge\ell!\prod_{k=1}^K\frac{b_k^{m_k}}{2m_k!},\qquad
 E\le\sum_{k=1}^K\left(1+\log2+\tfrac12\log m_k+\frac{1}{db_k}\right).
\]
\end{lemma}
\begin{proof}
We have $\sum m_k=\ell$ and $|m_k-db_k|<1$. First distribute the $\ell$ positions among the blocks, in $\ell!/\prod m_k!$ ways. In each block fill its positions independently and uniformly with its indices. Each index has multiplicity distributed as $Y_k$, so by the union bound at least half the fillings work in each block. This proves the first inequality. Taking logarithms and applying \eqref{eq:fact} gives
\[
 E\le\sum_k(1+\log2+\tfrac12\log m_k)+\sum_k m_k\log\frac{m_k}{db_k}.
\]
Using $\log x\le x-1$ and $\sum_k(m_k-db_k)=0$, the last sum is at most $\sum_k(m_k-db_k)^2/(db_k)\le\sum_k1/(db_k)$.
\end{proof}

\begin{proposition}\label{prop:near}
If $d\ge10^5$ is an integer and $r\ge d^2$ is a multiple of $d$, then
\[
 F(r(d+1)+9)\ge\frac{2^{rd-2d-1}r^{rd}(6d)^{-r/d}}{2rd\,2^r r!}.
\]
For $\lambda\ge50001$, $|\log F(n)-J|\le3nu^2$.
\end{proposition}
\begin{proof}
Take $\ell=rd$, $\Delta=\lceil2\sqrt{d\log d}\rceil$ and $D=d+\Delta$. Then $\Delta\le d/8$ and $\Delta^2\le4.01d\log d$, since $2\sqrt{(\log d)/d}+1/d$ and $1/\sqrt{d\log d}$ decrease from their values at $10^5$.

We verify Proposition~\ref{prop:count}(ii) even for a single vector in this range. Write $t_i=d_i-d$. The positive $t_i$ have sum $P$ equal to the sum of the absolute values of the negative ones, so $P\le r\Delta/2$. Comparing factors above and below $d$ gives
\[
 \frac{\prod_i d_i!}{(d!)^r}
 \le\left(\frac{d+\Delta}{d-\Delta}\right)^P
 \le\exp(1.02r\Delta^2/d),
\]
since $\log((1+x)/(1-x))=\int_0^x2/(1-t^2)\,dt\le2.04x$ for $0\le x\le1/8$. By \eqref{eq:fact},
\[
 E/r\le1+\tfrac12\log d+1.02\Delta^2/d
 \le1+4.6\log d\le d/1024-1.6.
\]
The last difference is positive at $10^5$ and increasing. Also $r\ge10^{10}>2^{33}$.

Use blocks of size $d$, each of sum $d^2$. By \eqref{eq:tail} the failure probability for one index is at most $2\exp(-\Delta^2/(2.09d))\le2d^{-1.9}$, and $2d^{-0.9}<1/2$. The first bound of Lemma~\ref{lem:blocks} and \eqref{eq:fact} now give
\[
 T\ge (rd)!\left(\frac{d^{d^2}}{2(d^2)!}\right)^{r/d}
 \ge r^{rd}(2ed)^{-r/d}\ge r^{rd}(6d)^{-r/d}.
\]
This family satisfies (ii) by the single-vector estimate, so \eqref{eq:many} and $D\le2d$ prove the first assertion.

For $\lambda\ge50001$ take $b=d$ in \eqref{eq:round}. Then $d\ge10^5$, $c\le y\le c+1.02$, and
\[
 E\le(r/d)\log(6d)\le\frac{n\log(12\lambda)}{2\lambda(2\lambda-1)}
 \le\frac{n\log c}{c^2},
\]
since $12\lambda<c^2$. Also $R\lambda+5\lambda\le6\lambda^3\le n/c^2$ since $e^\lambda/\lambda^5>6$ and is increasing. By \eqref{eq:roundloss} and Lemma~\ref{lem:J},
$\log F(n)\ge J-n(3\log c+1)/c^2\ge J-3nu^2$. The upper bound is in the same lemma.
\end{proof}

\subsection*{The choice of rank}
For $d\ge3000$, $r\ge\max(2^{33},d^2)$ and $D=\lfloor9d/8\rfloor$, Proposition~\ref{prop:count}(ii) applies to any family with $|d_i-d|\le d/8$ and $T\ge e^{-r}r^\ell$, since $3000/1024-1.6>1$. Here $d$ need not be integral.

\begin{proof}[Proof of Theorem~\ref{thm:power}]
The upper estimates follow from \eqref{eq:upper} and Lemma~\ref{lem:max}. Suppose $\lambda\ge2000$ and take
\[
 r=\lfloor n/(2W)\rfloor,\qquad
 \ell=n-r-9,\qquad d=\ell/r,\qquad D=\lfloor9d/8\rfloor.
\]
By \eqref{eq:W}, $2W\le n/r\le 2W/(1-2W/n)\le2W+0.01$, since $4(\lambda+1/2)^2/(n-2\lambda-1)<0.01$. Thus $r\ge n/(2\lambda+1.01)>900$ and
\begin{equation}\label{eq:d}
 1.98\lambda\le 2W-1.01\le d\le2\lambda+0.01,\qquad
 \frac n{2\lambda+1.01}\le r\le\frac n{1.98\lambda}.
\end{equation}
Here $2\log(\lambda+1/2)+0.01\le0.02\lambda$ at $2000$ and the right side grows faster. In particular $d\ge3960$ and $r\ge\max(2^{33},d^2)$, using $e^\lambda\ge(2\lambda+2)^4$.

Put $b=\lfloor n^{1/80}\rfloor$ and $K=\lfloor r/b\rfloor$. Since $n^{1/80}\ge e^{25}$ and $n^{79/80}\ge2\lambda+1.01$, we have $n^{1/80}/2\le b\le r$ and $1\le K\le1.02 n^{79/80}/\lambda$ by \eqref{eq:d}. Use $K-1$ blocks of size $b$ and a last block of size between $b$ and $2b$. In Lemma~\ref{lem:blocks} take $\Delta=d/8$. Then $m_k>db_k-1>0$ and $|\mu-d|<1$ for $\mu=m_k/b_k$. With $t=d/8-1$, a deviation from $d$ of more than $\Delta$ implies a deviation from $\mu$ of at least $t$. Since $t\ge0.9979d/8$ and $\mu+t/3\le d+1+d/24\le1.042d$,
\[
 \frac{t^2}{2(\mu+t/3)}\ge\frac{0.9979^2d}{64\cdot2.084}
 \ge d/136\ge0.01455\lambda .
\]
By \eqref{eq:tail}, $b_k\Pr(|Y_k-d|>\Delta)\le4n^{1/80-0.01455}\le4e^{-4.1}<1/2$.

Since $m_k<2dn^{1/80}+1\le4.1\lambda n^{1/80}$, each summand in Lemma~\ref{lem:blocks} is at most $1.7+\frac12\log(4.1\lambda)+\lambda/160\le\lambda/100$ by comparison of values at $2000$ and derivatives thereafter. Thus $E\le K\lambda/100\le0.0102 n^{79/80}$, and $E\le r$ since $K\le r/b$ and $b\ge\lambda/100$ by the increase of $e^{\lambda/80}/\lambda$. We may therefore use \eqref{eq:loss}. Since $\Phi(r)\ge H-\lambda-1$, $2r\le n$ and $(D+2)\log2\le1.6\lambda$ by \eqref{eq:d}, we obtain
\[
 \log F(n)\ge H-0.0102n^{79/80}-13\lambda\ge H-n^{79/80}.
\]
Here $n^{79/80}\ge 20\lambda$ by monotonicity of $e^{79\lambda/80}/\lambda$. Since $M\le H$ and $4\sqrt n\le n^{79/80}$, \eqref{eq:upper} proves the assertion about $M$ as well.
\end{proof}

\subsection*{Expansion}
We have $H/n=\lambda-1-\log W+1/W$ by \eqref{eq:W}. Thus
\[
 F(n)^{1/n}=\frac n{eW}\,e^{1/W}(1+O(n^{-1/80})),
\]
and the error in $\log F(n)/n$ is smaller than every fixed power of $1/\lambda$. In particular
\begin{equation}\label{eq:expansion}
 \log F(n)=A-n+\frac{n(\log\lambda+1/2)}{\lambda}
 +\frac{n(\log\lambda-1/2)^2}{2\lambda^2}
 +O\left(\frac{n(\log\lambda)^3}{\lambda^3}\right).
\end{equation}
Indeed put $P=\lambda+1/2$, $Q=\log P$ and $\theta=(\log W)/P$. Then $W=P(1-\theta)$ and $0<\theta<Q/P$. From $P\theta=Q+\log(1-\theta)=Q-\theta+O(\theta^2)$ we obtain $\theta=Q/P-Q/P^2+O(Q^2/P^3)$. Hence
\[
 -\log W+1/W
 =-Q+\theta+\theta^2/2+(1+\theta)/P+O(Q^3/P^3)
 =-Q+\frac{Q+1}{P}+\frac{Q^2}{2P^2}+O(Q^3/P^3).
\]
Using $Q=\log\lambda+1/(2\lambda)-1/(8\lambda^2)+O(\lambda^{-3})$ and $1/P=1/\lambda-1/(2\lambda^2)+O(\lambda^{-3})$ gives \eqref{eq:expansion}.

\section{Computability}

\begin{proof}[Proof of Theorem~\ref{thm:degree}]
For each $n$ effectively list the finite set $\mathcal P_n$ of presentations on $x_1,\ldots,x_r$, $0\le r\le n$, with a set of nonempty cyclically reduced relators and length at most $n$. It suffices to list subsets of words of length at most $n-r$ and test the conditions. Every finite presentation can be put in this form for its length bound by renaming, freely and cyclically reducing, and removing empty words and duplicates. Cyclic reduction replaces a relator by a conjugate, preserving its normal closure.

Isomorphism of two presented groups is recursively enumerable. Enumerate pairs of substitutions sending each generator on either side to a word on the other. Require that each relator map to the identity and that both composites fix every generator in the respective groups. These finitely many word equalities have enumerable certificates, since a word represents the identity precisely when it freely equals a product of conjugates of relators and their inverses. Searching all substitutions and certificates by increasing total size therefore detects exactly the pairs admitting mutually inverse homomorphisms.

Let $a(t,n)$ count the classes of the equivalence relation generated by pairs detected in $\mathcal P_n$ by stage $t$. This is computable and nonincreasing in $t$. Its classes refine the isomorphism classes and eventually coincide with them by finiteness. A halting oracle decides which searches succeed, so computes $F(n)$.

Conversely, given $F(n)$, wait for $a(t,n)=F(n)$. A refinement with the same finite number of classes is equality. Thus we can decide isomorphism on $\mathcal P_n$, in particular triviality by comparison with the empty presentation.

By the theorem of Fridman, Clapham and Boone \cite[Theorem~2.7]{Mi} there is a finitely presented group $U$ whose word problem has the recursively enumerable degree $0'$ of the halting problem. The Adian--Rabin construction in \cite[Lemma~3.6, in the proof of Theorem~3.3]{Mi} effectively gives, from a word $w$ in the generators of $U$, a finite presentation of a group which is trivial if $w=1$ in $U$ and contains a copy of $U$ otherwise. In the latter case $U$ is nontrivial since $w\ne1$. Applying the preceding decision procedure at the length of this presentation solves the word problem of $U$ with oracle $F$. Thus the halting problem reduces to $F$. If $F$ were recursive, a program could halt on input $i$ exactly when program $i$ does not halt on input $i$. Taking its own index as input gives a contradiction.
\end{proof}

\section{Formal verification and provenance}\label{sec:provenance}

\subsection*{Lean}
Theorems~\ref{thm:growth} and~\ref{thm:degree} and the estimates of Theorem~\ref{thm:power} have been checked in Lean~4 (version 4.35.0) with Mathlib (commit \texttt{56a00585}). The proof uses no axioms besides \texttt{propext}, \texttt{Classical.choice} and \texttt{Quot.sound}. GPT-6.3 Astra wrote the Lean proof. It takes its own route and uses neither the Adian--Rabin construction nor Whitehead's theorem nor Bass--Serre theory. Claude Opus 5.5 (Anthropic) rebuilt it from its source, checked it with the independent kernel nanoda and compared its definitions with the claims of run 70. The declaration \nolinkurl{Kourovka1256.growth_and_computability} has no additional hypotheses. For each natural number $n$ it uses all ranks $r$ and finite sets of cyclically reduced lists of signed letters on $r$ generators with $r$ plus the sum of the list lengths at most $n$. It asserts that the quotient by isomorphism of the presented groups is finite, that its cardinality is positive, and that this count satisfies all the bounds and limits in Theorem~\ref{thm:growth}. For $n\ge e^{2000}$ it asserts existence and uniqueness of $W>1$ satisfying the logarithmic equation, the exponential identity, existence of the maximum $M$, and both estimates of Theorem~\ref{thm:power}.

It also asserts noncomputability, the existence of the computable approximation in Theorem~\ref{thm:degree}, and both reductions. The halting function is $1$ on encodings of pairs of a partial recursive program and an input on which it halts, and $0$ elsewhere. A reduction uses a computable procedure given the input and a finite initial segment of the oracle's values. For each input some segment must give an answer and every answer must be correct. This gives an oracle algorithm by trying successive segments. Conversely, with $k$ values one can simulate an oracle algorithm for $k$ steps, giving no answer on timeout or a query beyond the segment. A terminating computation succeeds for sufficiently large $k$.

The declaration omits the assertions about $W$ below $e^{2000}$, the bounds starting at $e^{32}$ and $e^{40}$, the location of the maximizing rank, Proposition~\ref{prop:near} and the expansion~\eqref{eq:expansion}. The intermediate lemmas of this paper are not part of the statement. The files are available at \url{https://coldharvest.io/run/70}.

\subsection*{Use of AI}
The proof comes from a run by Bruce Allen on December 19, 2026.
\begin{itemize}
\item GPT-6.3 Astra (OpenAI) wrote an outline: the first-order growth of $\log F(n)$, the marking of words in a free group by commuting torsion elements, and the lower bound with marks at the primes $2$, $3$ and $5$.
\item Claude Fable 5.2 (Anthropic), given that outline, wrote and criticized the proof in run 70 of ColdHarvest, a public record of AI attempts on open problems. The outline and the proof are both on the page of that run.
\item GPT-6.3 Astra drafted the text of this paper from those sources. Claude Opus 5.6 checked the draft.
\end{itemize}
The author built ColdHarvest and directed the work. To our knowledge, no human expert has checked the proofs.

\subsection*{Earlier work}
The fixed-rank results of \cite{K,KS,KSS} give the superexponential lower bound explained in the introduction. They give no uniform estimate at ranks of order $n/\log n$. In searches through December 24, 2026, we found no earlier source for the asymptotic formula, but those searches were not exhaustive. The edition of the Kourovka Notebook dated December 14, 2026 lists the problem without a solution. We would be glad to hear of any work that we missed.


\begin{thebibliography}{9}

\bibitem{BGKLP} L. Babai, A. J. Goodman, W. M. Kantor, E. M. Luks and P. P. P\'alfy, \emph{Short presentations for finite groups}, J. Algebra \textbf{194} (1997), no.~1, 79--112. \href{https://doi.org/10.1006/jabr.1996.6980}{doi:10.1006/jabr.1996.6980}.

\bibitem{Dr} C. Droms, \emph{Isomorphisms of graph groups}, Proc. Amer. Math. Soc. \textbf{100} (1987), no.~3, 407--408. \href{https://doi.org/10.1090/S0002-9939-1987-0891135-1}{doi:10.1090/S0002-9939-1987-0891135-1}.

\bibitem{K} I. Kapovich, \emph{Small cancellation stability and isomorphism rigidity for generic finitely presented groups}, \href{https://arxiv.org/abs/2608.17238}{arXiv:2608.17238}, 2026.

\bibitem{KS} I. Kapovich and P. Schupp, \emph{Delzant's $T$-invariant, Kolmogorov complexity and one-relator groups}, Comment. Math. Helv. \textbf{80} (2005), no.~4, 911--933. \href{https://doi.org/10.4171/CMH/39}{doi:10.4171/CMH/39}.

\bibitem{KSS} I. Kapovich, P. Schupp and V. Shpilrain, \emph{Generic properties of Whitehead's algorithm and isomorphism rigidity of random one-relator groups}, Pacific J. Math. \textbf{223} (2006), no.~1, 113--140. \href{https://doi.org/10.2140/pjm.2006.223.113}{doi:10.2140/pjm.2006.223.113}.

\bibitem{Kou} E. I. Khukhro and V. D. Mazurov (eds.), \emph{Unsolved Problems in Group Theory. The Kourovka Notebook}, No.~21, \href{https://arxiv.org/abs/1401.0300v52}{arXiv:1401.0300v52}, December 14, 2026.

\bibitem{Mi} C. F. Miller III, \emph{Decision problems for groups --- survey and reflections}, in: Algorithms and Classification in Combinatorial Group Theory, Math. Sci. Res. Inst. Publ. \textbf{23}, Springer-Verlag, New York, 1992, pp.~1--59. \href{https://doi.org/10.1007/978-1-4613-9730-4_1}{doi:10.1007/978-1-4613-9730-4\_1}.

\bibitem{NS} A. Nies and A. Sorbi, \emph{Calibrating word problems of groups via the complexity of equivalence relations}, Math. Structures Comput. Sci. \textbf{28} (2018), no.~3, 457--471. \href{https://doi.org/10.1017/S0960129516000335}{doi:10.1017/S0960129516000335}. We use the numbering of \href{https://arxiv.org/abs/1609.03371}{arXiv:1609.03371}.

\bibitem{Se} J.-P. Serre, \emph{Trees}, translated from the French by J. Stillwell, Springer-Verlag, Berlin, 1980.

\end{thebibliography}
\end{document}